\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Joint upper fluctuations of the capacity of the range and of the projected volume},pdfauthor={Jaideep Sai Padhi}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem*{openproblem}{Open problem 1.8 of \cite{DO}}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Corr}{\operatorname{Corr}}
\renewcommand{\Cap}{\operatorname{Cap}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tube}{\mathbb{T}}
\numberwithin{equation}{section}
\title[Joint upper fluctuations of capacity and projected volume]{Joint upper fluctuations of the capacity of the range and of the projected volume}
\author{Jaideep Sai Padhi}
\address{Purdue University, West Lafayette, IN, USA}
\email{jpadhi@purdue.edu}
\date{January 1, 2027}

\begin{document}

\begin{abstract}
Let $R_n$ be the capacity of the range of simple random walk on $\Z^d$, $d\ge4$, and $V_{d-2}(n)$ the number of sites visited by its projection to the first $d-2$ coordinates. Dembo and Okada asked whether $R_n$ and $V_{d-2}(n)$ reach their laws of the iterated logarithm at the same times. They do in $d=4$, and they do not in $d\ge5$.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $(S_i)_{i\ge0}$ be simple random walk (srw) on $\Z^d$, $d\ge3$. For finite $A\subset\Z^d$ let $\tau_A$ be the first positive hitting time of $A$ and $\Cap(A):=\sum_{x\in A}\Prob_x(\tau_A=\infty)$. Write $G(x,y)=G(y-x)$ for the Green's function, $\cR_n:=\{S_1,\dots,S_n\}$, and $R_n:=\Cap(\cR_n)$. As in \cite{DO}, $\ov X:=X-\E X$ and $\log_k a:=\log(\log_{k-1}a)$.

Laws of large numbers and central limit theorems for $R_n$ are due to Asselah, Schapira and Sousi \cite{ASSd,ASS4} and Schapira \cite{Sch}. Dembo and Okada \cite[Thms.~1.3--1.4]{DO} proved the law of the iterated logarithm (lil): for $d\ge4$, a.s.,
\begin{equation}\label{eq:DOlil}
\limsup_{n\to\infty}\frac{\ov R_n}{h_d(n)}=1,\qquad
h_4(n):=\frac{\pi^2}{8}\,\frac{n\log_3 n}{(\log n)^2},\quad
h_d(n):=\sigma_d\sqrt{2n(1+\mathbf 1_{\{d=5\}}\log n)\log_2 n}\ \ (d\ge5),
\end{equation}
with $\sigma_d^2$ the constant in $\Var(R_n)$ (\cite[Thm.~A]{Sch} for $d=5$, \cite[Lemma~3.3]{ASSd} for $d\ge6$). Up to constants these are the lil scales of the range of a walk in dimension $d-2$, and Dembo and Okada asked the following.

\begin{openproblem}
Consider the srw $S_i=(S^1_i,\dots,S^d_i)\in\Z^d$, $d\ge4$. For $d'=d-2$, let $\hat S^{d'}_i=(S^1_i,\dots,S^{d'}_i,0,0)$ and $V_{d'}(n)=|\{\hat S^{d'}_1,\dots,\hat S^{d'}_n\}|$. Pick non-random $\psi_{d'}(n)$ such that a.s.\ $\limsup_{n}\ov V_{d'}(n)/\psi_{d'}(n)=1$. We then conjecture that for $h_d(n)$ of Theorems 1.3--1.4 and any $\eps>0$,
\[
\Prob\big(\{\ov R_n\ge(1-\eps)h_d(n)\}\cap\{\ov V_{d'}(n)\ge(1-\eps)\psi_{d'}(n)\}\ \text{i.o.}\big)=1 .
\]
\end{openproblem}

The projection $\hat S_i:=(S^1_i,\dots,S^{d'}_i)$ is a lazy walk on $\Z^{d'}$ with holding probability $2/d$. The lil for its range is due to \cite[Thm.~1.6]{BCR} ($d'=2$), \cite{BK} ($d'=3$) and \cite{JP72} ($d'\ge4$), with normalizers
\begin{equation}\label{eq:psiintro}
\psi_2(n)=\frac\pi2\,\frac{n\log_3n}{(\log n)^2},\qquad
\psi_{d-2}(n)=\tau_d\sqrt{2\varsigma_n^2\log_2n}\quad(d\ge5),
\end{equation}
where $\varsigma_n^2:=n$ for $d\ge6$, $\varsigma_n^2:=n\log n$ for $d=5$, and $\Var V_{d-2}(n)\sim\tau_d^2\varsigma_n^2$ with $\tau_d\in(0,\infty)$ (see \eqref{eq:psi2} and Section~\ref{ss:inputs}). The answer is yes for $d=4$ and no for $d\ge5$.

\begin{mainthm}\label{thm:A}
Let $d=4$. For every $\eps>0$,
\[
\Prob\big(\{\ov R_n\ge(1-\eps)h_4(n)\}\cap\{\ov V_{2}(n)\ge(1-\eps)\psi_{2}(n)\}\ \text{i.o.}\big)=1 .
\]
\end{mainthm}

\begin{mainthm}\label{thm:B}
Let $d\ge5$ and $\ov\rho_d:=\limsup_{n\to\infty}\Corr\big(R_n,V_{d-2}(n)\big)$. Then $\ov\rho_d\le\sqrt{(d-2)/(d-1)}<1$, and for every $c>\ov\rho_d$ there is $\eps>0$ with
\begin{equation}\label{eq:star}
\Prob\big(\{\ov R_n\ge(1-\eps)\,h_d(n)\}\cap\{\ov V_{d-2}(n)\ge c\,\psi_{d-2}(n)\}\ \text{i.o.}\big)=0 .
\end{equation}
In particular the conjecture fails for every $d\ge5$.
\end{mainthm}

Let $\cG$ be the $\sigma$-field of everything the projection records: for each step, whether it moves one of the last two coordinates, and if not, the step itself. Then $V_{d-2}(n)$ is $\cG$-measurable.

\begin{mainthm}\label{thm:sym}
For every $d\ge3$ and $n\ge1$, $\displaystyle\E\Var(R_n\mid\cG)\ \ge\ \frac1{d-1}\Var R_n$.
\end{mainthm}

Hence $\Corr(R_n,V_{d-2}(n))^2\le\Var\E[R_n\mid\cG]/\Var R_n\le(d-2)/(d-1)$.

\emph{Idea of the proofs.} Call a step \emph{hidden} if it moves coordinate $d-1$ or $d$, and \emph{visible} otherwise. Theorem~\ref{thm:A}: split $[0,N]$ into $k\asymp\log_2N$ blocks. Each of $\ov R_N$ and $\ov V_2(N)$ is a deterministic gain of the size of the envelope, plus block fluctuations, minus overlaps between blocks. Blocks $s$ apart overlap at order $1/s$. Summed, that is as large as the gain. If every block moves a few diffusive lengths along $e_1$, the overlap drops to $O(1/s^2)$ in $\Z^4$ and in $\Z^2$ simultaneously. This costs a factor $(\log N)^{-O(1)}$ in probability. Compare \cite[(4.36)]{DO} and the drift argument of \cite{AO3} for Strassen's lil in $d=3$.

Theorem~\ref{thm:B}: the projection knows a step is hidden but not which of the four hidden directions it took. This lost information is worth at least $\frac1{d-1}\Var R_n$ (Theorem~\ref{thm:sym}), so $\ov\rho_d<1$; combined with an lil upper bound for $\ov R_n/\sigma_d+t\,\ov V_{d-2}(n)/\tau_d$ (Lemma~\ref{lem:A}), that is enough.

Section~\ref{sec:d4} has Theorem~\ref{thm:A}, Section~\ref{sec:B} has Theorems~\ref{thm:sym} and~\ref{thm:B}, and the Appendix has Lemma~\ref{lem:A}. Constants $C,c$ vary from line to line.

\noindent\textbf{Acknowledgment.} Thanks to Amir Dembo for suggesting the question, for his encouragement, and for proposing a short note. His comments on a longer first proof for $d\ge5$ led to the proof of Theorem~\ref{thm:sym} given here.

\section{\texorpdfstring{Simultaneous extremes in $d=4$: Theorem~\ref{thm:A}}{Simultaneous extremes in d=4: Theorem A}}\label{sec:d4}

\subsection{Setup}\label{sec:prelim}
Let $d=4$. Half the steps are hidden, so $\hat S$ is the lazy walk on $\Z^2$ with holding probability $1/2$ and covariance $\Gamma_2=\frac14I$. It is symmetric and generates $\Z^2$, so by \cite[Thm.~1.6]{BCR}
\begin{equation}\label{eq:psi2}
\psi_2(n)=2\pi\sqrt{\det\Gamma_2}\;\frac{n\log_3n}{(\log n)^2}=\frac\pi2\,\frac{n\log_3n}{(\log n)^2}.
\end{equation}
Write $V(n):=V_2(n)$, $\cR[a,b]:=\{S_a,\dots,S_b\}$, $\hat\cR(a,b]:=\{\hat S_{a+1},\dots,\hat S_b\}$ and $\hat\cR_n:=\hat\cR(0,n]$. By \cite[(4.13)]{DO},
\begin{equation}\label{eq:G}
G(x)\le C(|x|\vee1)^{-2},\qquad x\in\Z^4 .
\end{equation}

\emph{Blocks.} Fix $\gamma>0$ (chosen in Section~\ref{sec:proof}), let $k:=2^\ell$ with $\ell:=\lfloor\log(\gamma\log_2N)/\log2\rfloor$, and $m:=N/k$; we only use $N$ divisible by $k$. Then $k\le\gamma\log_2N$ and
\begin{equation}\label{eq:logk}
\log k=\log_3N+O(1),\qquad \log m=(1+o(1))\log N .
\end{equation}
Block $j$ ($0\le j<k$) is the time interval $[jm,(j+1)m]$, with range $P_j:=\cR[jm,(j+1)m]$. Let $U_j:=\Cap(P_j)$ and $\hat U_j:=|\hat\cR(jm,(j+1)m]|$; these are i.i.d.\ over $j$, with the laws of $R^\circ_m:=\Cap\cR[0,m]$ and $V(m)$. Note $0\le R^\circ_n-R_n\le1$. The losses from adding block $j$ to the past are
\[
V_j:=\Cap\cR[0,jm]+U_j-\Cap\cR[0,(j+1)m]\ \ge\ 0,\qquad I_j:=|\hat\cR_{jm}\cap\hat\cR(jm,(j+1)m]|,
\]
and summing over $j$,
\begin{align}
\ov{R^\circ_N}&=\big(k\E R^\circ_m-\E R^\circ_N\big)+\sum_{j=0}^{k-1}\ov U_j-\sum_{j=1}^{k-1}V_j,\label{eq:decR}\\
\ov V(N)&=\big(k\E V(m)-\E V(N)\big)+\sum_{j=0}^{k-1}\ov{\hat U}_j-\sum_{j=1}^{k-1}I_j.\label{eq:decV}
\end{align}
The first term is deterministic, the second has independent centred summands, and the third is nonnegative; we must make the third small.

\emph{Cross terms.} For finite $A\subset\Z^4$ let $e_A(y):=\Prob_y(H^+_A=\infty)\mathbf 1_A(y)$ and $\langle e_A,Ge_B\rangle:=\sum_{y,z}e_A(y)G(y,z)e_B(z)$. Since $e_A\le\mathbf 1_A$ and $\Cap A=\sum e_A$,
\begin{equation}\label{eq:cross}
\langle e_A,Ge_B\rangle\ \le\ \Cap A\cdot\Cap B\cdot\max_{y\in A,\,z\in B}G(y,z).
\end{equation}
By \cite[Prop.~1.6]{ASS4}, for finite $A,B$,
\begin{equation}\label{eq:ASS}
\Cap(A\cup B)=\Cap A+\Cap B-\chi(A,B)-\chi(B,A)-\delta(A,B),\qquad 0\le\delta(A,B)\le\Cap(A\cap B),
\end{equation}
with $\chi(A,B):=\sum_{y\in A,z\in B}\Prob_y(H^+_{A\cup B}=\infty)G(y,z)e_B(z)$. Escape probabilities decrease as the set grows, so if $A=\bigcup_bA_b$ and $A'\subseteq A$,
\begin{equation}\label{eq:loc}
\chi(A,B)+\chi(B,A)\le\chi(A',B)+\chi(B,A')+\sum_{b:\,A_b\not\subseteq A'}\big(\langle e_{A_b},Ge_B\rangle+\langle e_B,Ge_{A_b}\rangle\big).
\end{equation}

\emph{Inputs.}
\begin{enumerate}[label=(I\arabic*)]
\item\label{I1} \emph{Gains:} $k\E R^\circ_m-\E R^\circ_N=(1+o(1))h_4(N)$ and $k\E V(m)-\E V(N)=(1+o(1))\psi_2(N)$.
For $R$ this is \cite[(4.33)]{DO}. There $k=2^p$ with $p=\lfloor(\log_3N-\kappa_0)/\log2\rfloor$ \cite[before (4.24)]{DO}, but the argument only uses $\log k=(1+o(1))\log_3N$, so it holds for our $k$ and any fixed $\gamma>0$; passing from $R$ to $R^\circ$ costs at most $k+1=o(h_4(N))$.
For $V$, \cite[(2.1)--(2.3), (3.1)--(3.2)]{BCR} give $k\E V(m)-\E V(N)\sim2\pi\sqrt{\det\Gamma_2}\,N\log k/(\log N)^2$ when $\log k=o((\log N)^{1/2})$; now use \eqref{eq:logk} and \eqref{eq:psi2}.
\item\label{I2} \emph{Two adjacent blocks:}
\begin{itemize}
\item $\E R^\circ_m\le Cm(\log m)^{-1}$, by \cite[Thm.~1.1]{ASS4}, $R^\circ_n\le n+1$ and bounded convergence;
\item $\E[\chi(P_0,P_1)+\chi(P_1,P_0)]\le Cm(\log m)^{-2}$, by \cite[Props.~2.3 and~6.1]{ASS4};
\item $\E|P_0\cap P_1|\le C\log m$, as in the proof of \cite[Prop.~2.3]{ASS4} (see \cite[\S3.4]{Law});
\item two independent copies of $\hat S$ from a common point share in mean at most $Cm(\log m)^{-2}$ sites up to time $m$, by \cite[(2.14)]{BCR} with $p=2$ (time $0$, omitted there, changes this by at most $2$).
\end{itemize}
\item\label{I3} \emph{Variances:} $\Var(R_m)$ and $\Var(V(m))$ are $O(m^2(\log m)^{-4})$, by \cite[Cor.~1.5]{ASS4} (cf.\ \cite[(4.58)]{DO}) and by the exponential bound $\sup_m\E\exp\{\theta(\log m)^2m^{-1}|\ov{V(m)}|\}<\infty$, $\theta>0$, of \cite[Thm.~2.3, (2.17)]{BCR}.
\end{enumerate}

\subsection{The tube event}\label{sec:tube}
Let $\xi_j:=S^1_{jm}$ and
\[
\Tube_j:=\Big\{S^1_r\in\big[\xi_j-\sqrt m,\,\xi_j+5\sqrt m\big]\ \forall r\in[jm,(j+1)m],\ S^1_{(j+1)m}\in\big[\xi_j+4\sqrt m,\,\xi_j+5\sqrt m\big]\Big\}.
\]
So each block moves the first coordinate forward by $4$ to $5$ diffusive lengths without dropping back more than one. $S^1$ is a lazy walk with step variance $1/4$. If $2q$ is the probability that Brownian motion with that variance stays in $[-1,5]$ on $[0,1]$ and ends in $[4,5]$, Donsker's theorem gives $\Prob(\Tube_j)\ge q$ for large $m$. Let
\[
B_j:=\{\ov U_j\ge-c_1m(\log m)^{-2}\}\cap\{\ov{\hat U}_j\ge-c_1m(\log m)^{-2}\}.
\]
We fix $c_1$ so large that $\Prob(B_j^c)\le2C/c_1^2\le q/2$ (Chebyshev and \ref{I3}), and put $\Tube:=\bigcap_{j<k}(\Tube_j\cap B_j)$. These $k$ events are independent, each of probability at least $q/2$. Hence $\Prob(\Tube)\ge(q/2)^k$, and if $Z\ge0$ is a function of the blocks in $J$ only,
\begin{equation}\label{eq:cond}
\E[Z\mid\Tube]=\frac{\E\big[Z\prod_{j\in J}\mathbf 1_{\Tube_j\cap B_j}\big]}{\prod_{j\in J}\Prob(\Tube_j\cap B_j)}\le\Big(\frac2q\Big)^{|J|}\E Z .
\end{equation}
Take blocks $b<j$ with $s:=j-b\ge2$. On $\Tube$, $\xi_j\ge\xi_b+4s\sqrt m$, while $S^1\le\xi_b+5\sqrt m$ during block $b$ and $S^1\ge\xi_j-\sqrt m$ during block $j$. So the two blocks are $(4s-6)\sqrt m\ge2(s-1)\sqrt m$ apart in the first coordinate, which the projection keeps:
\begin{equation}\label{eq:sep}
\text{on }\Tube,\ s=j-b\ge2:\quad \hat P_b\cap\hat P_j=\emptyset\ (\text{hence }P_b\cap P_j=\emptyset),\qquad |y-z|\ge2(s-1)\sqrt m\ \ (y\in P_b,\ z\in P_j).
\end{equation}
The heart of the matter is that on $\Tube$ the losses are a factor $\log_3N$ below the gain $N\log_3N(\log N)^{-2}$. ($C_q$ depends on $q$.)

\begin{lemma}\label{lem:tube}
For all large $N$, $\displaystyle\E\Big[\sum_{j=1}^{k-1}(V_j+I_j)\ \Big|\ \Tube\Big]\le C_q\,N(\log N)^{-2}$.
\end{lemma}

\begin{proof}
As $km=N$ and $m(\log m)^{-2}\le2m(\log N)^{-2}$ by \eqref{eq:logk}, it is enough to prove $\E[I_j\mid\Tube],\E[V_j\mid\Tube]\le C_qm(\log m)^{-2}$.

\emph{The term $I_j$.} On $\Tube$, \eqref{eq:sep} gives $I_j=I'_j:=|\hat\cR((j-1)m,jm]\cap\hat\cR(jm,(j+1)m]|$. Read block $j-1$ backwards from $\hat S_{jm}$. Since the steps are symmetric, $I'_j$ is at most the number of sites that two independent copies of $\hat S$, started at the same point, both visit before time $m$. By \ref{I2} this has mean at most $Cm(\log m)^{-2}$, and we finish with \eqref{eq:cond} for $|J|=2$.

\emph{The term $V_j$.} We apply \eqref{eq:ASS} with $A:=\cR[0,jm]=\bigcup_{b<j}P_b$ and $B:=P_j$, which gives $V_j=\chi(A,B)+\chi(B,A)+\delta(A,B)$. Only block $j-1$ can meet $P_j$, by \eqref{eq:sep}, so $\delta(A,B)\le|P_{j-1}\cap P_j|$. In \eqref{eq:loc} we keep $A':=P_{j-1}$ and estimate the older blocks $b\le j-2$ by \eqref{eq:cross}, \eqref{eq:sep} and \eqref{eq:G}. On $\Tube$ this gives
\[
V_j\ \le\ \underbrace{\chi(P_{j-1},P_j)+\chi(P_j,P_{j-1})+|P_{j-1}\cap P_j|}_{=:Q_j}\ +\ \sum_{b\le j-2}\frac{2C}{(j-b-1)^2m}\,U_bU_j .
\]
The term $Q_j$ depends only on blocks $j-1$ and $j$, and its law is the same as for $(P_0,P_1)$. So \ref{I2} and \eqref{eq:cond} give
\[
\E[Q_j\mid\Tube]\le(2/q)^2\big(Cm(\log m)^{-2}+C\log m\big)\le C_qm(\log m)^{-2}.
\]
For $b\le j-2$ the capacities $U_b$ and $U_j$ are independent and each has mean at most $Cm(\log m)^{-1}$. Therefore $\E[U_bU_j\mid\Tube]\le C_qm^2(\log m)^{-2}$, and the sum is at most
\[
\sum_{s\ge2}\frac{2C}{(s-1)^2m}\,C_qm^2(\log m)^{-2}=\frac{\pi^2}{3}\,C\,C_q\,m(\log m)^{-2}.\qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}\label{sec:proof}
Fix $\eps\in(0,1)$ and $\gamma:=(1.1\log(2/q))^{-1}$. Since $\Tube$ is rare we use the disjoint windows $(t_i,t_{i+1}]$, $t_i:=\lfloor\exp(i^{1.1})\rfloor$. In window $i$, apply Sections~\ref{sec:prelim}--\ref{sec:tube} to $S^{(i)}_r:=S_{t_i+r}-S_{t_i}$ with $t_{i+1}-t_i$ in place of $N$, block length $m_i:=\lfloor(t_{i+1}-t_i)/k_i\rfloor$ and $N_i:=k_im_i$; thus $t_{i+1}-t_i-N_i<k_i$ and $\log k_i=\log_3N_i+O(1)$. Objects built from $S^{(i)}$ carry a superscript $(i)$. Let $\cR'_i:=\cR(t_i,t_i+N_i]$, with projection $\hat\cR'_i$, and
\[
E_i:=\Tube^{(i)}\cap\Big\{\sum_{j=1}^{k_i-1}\big(V^{(i)}_j+I^{(i)}_j\big)\le\frac\eps8\,\frac{N_i\log_3N_i}{(\log N_i)^2}\Big\}.
\]

\emph{Step 1: a.s.\ $E_i$ occurs for infinitely many $i$.} By Lemma~\ref{lem:tube} and Markov's inequality, given $\Tube^{(i)}$ the sum exceeds its bound with probability at most $8C_q/(\eps\log_3N_i)\le1/2$ for large $i$. As $k_i\le\gamma\log_2t_{i+1}$ and $\log t_{i+1}\le(i+1)^{1.1}$,
\[
\Prob(E_i)\ge\tfrac12\Prob(\Tube^{(i)})\ge\tfrac12(q/2)^{k_i}\ge\tfrac12(\log t_{i+1})^{-\gamma\log(2/q)}\ge\tfrac12\,(i+1)^{-1}.
\]
The $E_i$ are independent, so the second Borel--Cantelli lemma applies.

\emph{Step 2: on $E_i$, for large $i$, $\ov{\Cap(\cR'_i)}\ge(1-\frac\eps2)h_4(N_i)$ and $\ov{|\hat\cR'_i|}\ge(1-\frac\eps2)\psi_2(N_i)$.} Drop the index $i$. Up to an error of $2$, $\ov{\Cap(\cR'_i)}$ is given by \eqref{eq:decR}. There the gain is $(1+o(1))h_4(N)$ by \ref{I1}; on the $B_j$ the block terms are at least $-c_1N(\log m)^{-2}=o(h_4(N))$; and on $E_i$ the coupling is at most $\frac\eps8N\log_3N/(\log N)^2=\frac\eps{\pi^2}h_4(N)$. Hence
\[
\ov{\Cap(\cR'_i)}\ \ge\ \Big(1-\frac\eps{\pi^2}-o(1)\Big)h_4(N)\ \ge\ \Big(1-\frac\eps2\Big)h_4(N).
\]
For $|\hat\cR'_i|$ the argument is the same, using \eqref{eq:decV} and $\frac\eps8N\log_3N/(\log N)^2=\frac\eps{4\pi}\psi_2(N)$.

\emph{Step 3: on $E_i$, for large $i$, $\ov R_n\ge(1-\eps)h_4(n)$ and $\ov V(n)\ge(1-\eps)\psi_2(n)$ at $n=t_{i+1}$.} Let $\Phi$ stand for $\Cap$ or for $|\cdot|$. Both are monotone and subadditive, and $\Phi(A)\le|A|$. The range $\cR_n$ is $\cR'_i$ together with at most $t_i+k_i$ further sites (and similarly for the projected ranges). Hence $\Phi(\cR'_i)\le\Phi(\cR_n)\le\Phi(\cR'_i)+t_i+k_i$, and taking expectations, $\ov{\Phi(\cR_n)}\ge\ov{\Phi(\cR'_i)}-t_i-k_i$. This error is negligible. Indeed $(i+1)^{1.1}-i^{1.1}\ge1.1\,i^{0.1}$ gives $t_i/t_{i+1}\le\exp(-i^{0.1})$, while $h_4(t_{i+1})/t_{i+1}\ge(\log t_{i+1})^{-2}\ge(i+1)^{-2.2}$. So $t_i+k_i$ is $o(h_4(t_{i+1}))$, and also $o(\psi_2(t_{i+1}))$. Since $N_i/t_{i+1}\to1$, the claim follows from Step 2.

Together, Steps 1 and 3 prove Theorem~\ref{thm:A}.\qed

\section{\texorpdfstring{Decorrelation in $d\ge5$: Theorem~\ref{thm:B}}{Decorrelation in d>=5: Theorem B}}\label{sec:B}

\subsection{Normalization and inputs}\label{ss:inputs}
Throughout this section $d\ge5$ and $d'=d-2$. We take $\varsigma_n$ as in \eqref{eq:psiintro} and set $\lambda_n:=\varsigma_n\sqrt{2\log_2n}$, so that $\psi_{d-2}(n)=\tau_d\lambda_n$. By \cite[(5.1)]{DO}, where $\varsigma_n$ is called $\rho_n$, we have $\Var(R_n)\sim\sigma_d^2\varsigma_n^2$. Note also that $h_d(n)\ge\sigma_d\lambda_n$.

\emph{The projected walk.} Let $N_n$ be the number of visible steps among the first $n$, and put $p:=d'/d$. Write $\mathsf T_k$ for the position of $\hat S$ after its $k$-th visible step, and $R^{\mathsf T}_m:=|\{\mathsf T_1,\dots,\mathsf T_m\}|$. Then $\mathsf T$ is a srw on $\Z^{d'}$ that is independent of $(N_n)$, and $V_{d'}(n)=R^{\mathsf T}_{N_n}+\eta_n$ for some $\eta_n\in\{0,1\}$.
\begin{itemize}
\item \emph{$d'\ge4$.} $\hat S$ is strongly transient, so by Jain and Pruitt \cite{JP,JP72}, $\Var V_{d'}(n)\sim\tau_d^2n$ with $\tau_d<\infty$, and $\limsup_n\ov V_{d'}(n)/(\tau_d\lambda_n)=1$ a.s. To see $\tau_d>0$, condition on $(N_n)$: by independence,
\[
\Var\big(V_{d'}(n)\mid(N_n)\big)^{1/2}\ \ge\ \mathsf v(N_n)^{1/2}-1,\qquad \mathsf v(m):=\Var R^{\mathsf T}_m ,
\]
and $\mathsf v(m)\ge cm$ for large $m$ \cite[Thm.~1]{JP}. Since $N_n\ge pn/2$ with probability tending to one, $\Var V_{d'}(n)\ge\E\Var(V_{d'}(n)\mid(N_n))\ge cn$.
\item \emph{$d'=3$.} As $m\mapsto R^{\mathsf T}_m$ is nondecreasing with increments in $\{0,1\}$,
\begin{equation}\label{eq:clock}
|V_3(n)-R^{\mathsf T}_{\lfloor pn\rfloor}|\le|N_n-pn|+2 .
\end{equation}
Since $\|N_n-pn\|_s\le C_s\sqrt n=o(\varsigma_n)$ for every $s$ and a.s.\ $|N_n-pn|=o(\lambda_n)$, the moment bounds, the variance $\Var R^{\mathsf T}_m\sim\tau_{\mathsf T}^2m\log m$ and the lil $\limsup_m\ov{R^{\mathsf T}_m}/(\tau_{\mathsf T}\lambda_m)=1$ of \cite{JP,BK} pass to $V_3$. This gives $\Var V_3(n)\sim\tau_5^2n\log n$ with $\tau_5^2=p\,\tau^2_{\mathsf T}$, and, since $\lfloor pn\rfloor$ takes every integer value and $\lambda_{\lfloor pn\rfloor}\sim\sqrt p\,\lambda_n$, $\limsup_n\ov V_3(n)/(\tau_5\lambda_n)=1$.
\end{itemize}
Set
\begin{equation}\label{eq:psi}
\psi_{d-2}(n):=\tau_d\lambda_n,\qquad X_n:=\ov R_n/\sigma_d,\qquad Y_n:=\ov V_{d-2}(n)/\tau_d,
\end{equation}
so $\Var X_n\sim\Var Y_n\sim\varsigma_n^2$ and $\rho_n:=\Corr(X_n,Y_n)$.

For $u\le v$ let $\cR(u,v]:=\{S_{u+1},\dots,S_v\}$, $R[u,v]:=\Cap(\cR(u,v])$ and $V[u,v]:=|\hat\cR(u,v]|$, and let $Q$ denote $R$ or $V$. For $u\le v\le w$ put $V^Q_{u,v,w}:=Q[u,v]+Q[v,w]-Q[u,w]\ge0$; then for $u_0\le u_1\le\dots\le u_q$,
\begin{equation}\label{eq:iter}
Q[u_0,u_q]=\sum_{l=1}^qQ[u_{l-1},u_l]-\sum_{l=2}^{q}V^Q_{u_0,u_{l-1},u_l}.
\end{equation}
Let $f_5(n):=\sqrt n$, $f_6(n):=\log(n+2)$ and $f_d(n):=1$ for $d\ge7$, so $f_d(n)\le C\varsigma_n/\sqrt{\log(n+2)}$.
\begin{enumerate}[label=(J\arabic*)]
\item\label{J1} \emph{Moments.} For every $s\ge2$, $\|\ov{Q[u,v]}\|_s\le C_s\varsigma_{v-u}$. For $Q=R$ see \cite[Lemma~5.2, (5.6)]{DO} (stated for $s\ge3$). For $Q=V$ and $d=5$ it is \cite[Lemma~3.3]{BK}, transferred by \eqref{eq:clock}; for $d\ge6$ it follows from the induction in the proof of \cite[Lemma~5.2]{DO}, with \ref{J2} in place of \cite[Lemma~5.1]{DO}.
\item\label{J2} \emph{Defects.} For every $s\ge1$, $\|V^Q_{u,v,w}\|_s\le C_sf_d(w-v)$. For $Q=R$ this is \cite[Lemma~5.1]{DO}, since $V^R_{u,v,w}\le\sup_{r\le v}V^R_{r,v,w}$. For $Q=V$, $V^V_{u,v,w}=|\hat\cR(u,v]\cap\hat\cR(v,w]|$; running the projection backwards from time $v$ (extended to an infinite walk) and forwards for $w-v$ steps bounds it by the intersection of the ranges of two independent srw's on $\Z^{d'}$ from a common point. For $d'=3$ the $k$-th moment of this intersection is at most $(k!)^2(C\sqrt{w-v})^k$. This follows from Kac's moment formula and $G_{\Z^3}(x)\asymp(1+|x|)^{-1}$; the case $k=4$ is \cite[(3.2)]{BK}. For $d'\ge4$ we argue as in the proof of \cite[Lemma~5.1]{DO}, with $G(x,y)$ replaced by $\mathbf 1_{x=y}$.
\end{enumerate}

\subsection{Proof of Theorem~\ref{thm:sym}}\label{ss:three}
Given $\cG$, the hidden increments are i.i.d.\ and uniform on $\{\pm e_{d-1},\pm e_d\}$. The idea is to split each martingale increment of $R_n$ into the part that comes from the choice of hidden direction and the rest. A symmetry argument then shows that the first part carries at least a $\frac1{d-1}$ share of the variance.

\begin{proof}[Proof of Theorem~\ref{thm:sym}]
We regard $F:=R_n$ as a function of the steps $\Delta_k:=S_k-S_{k-1}$, $k\le n$. Capacity is invariant under isometries, so $F$ is unchanged if the same permutation of the coordinates is applied to every step. Let $\mathcal F_k:=\sigma(\Delta_1,\dots,\Delta_k)$. Then $F-\E F=\sum_{k=1}^nD_k$ with $D_k=g_k(\Delta_k)-\bar g_k$. Here $g_k(x):=\E[F\mid\mathcal F_{k-1},\Delta_k=x]$ for $x\in\{\pm e_1,\dots,\pm e_d\}$, and $\bar g_k$ is the average of $g_k$ over these $2d$ points. We also write $a_c:=\frac12(g_k(e_c)+g_k(-e_c))$, $o_c:=\frac12(g_k(e_c)-g_k(-e_c))$ and $\bar a:=\frac1d\sum_ca_c$; note that $\bar g_k=\bar a$.

Let $H_k:=\{\Delta_k\in\{\pm e_{d-1},\pm e_d\}\}$ be the event that step $k$ is hidden, and let $h_k$ be the average of $g_k$ over these four points. Set $A_k:=\mathbf 1_{H_k}(g_k(\Delta_k)-h_k)$ and $B_k:=D_k-A_k$. The step $\Delta_k$ is independent of the other steps, and $\cG\vee\mathcal F_{k-1}$ tells us whether $H_k$ occurs but not which hidden direction was taken. Hence $\E[A_k\mid\cG\vee\mathcal F_{k-1}]=0$, and so $\E[F\mid\cG]-\E F=\E[\sum_kB_k\mid\cG]$. Moreover $\E[A_k\mid\mathcal F_{k-1}]=\E[B_k\mid\mathcal F_{k-1}]=0$. On $H_k$ we have $B_k=h_k-\bar g_k$, which is $\mathcal F_{k-1}$-measurable, so $\E[A_kB_k\mid\mathcal F_{k-1}]=0$. By Jensen and orthogonality of martingale differences,
\[
\Var\E[F\mid\cG]\ \le\ \E\Big(\sum_kB_k\Big)^2=\Var F-\sum_k\E A_k^2,\qquad\text{i.e.}\qquad \E\Var(F\mid\cG)\ge\sum_k\E A_k^2 .
\]
Directly,
\[
\E[D_k^2\mid\mathcal F_{k-1}]=\frac1d\sum_{c=1}^d\big(o_c^2+(a_c-\bar a)^2\big),\qquad \E[A_k^2\mid\mathcal F_{k-1}]=\frac1d\Big(o_{d-1}^2+o_d^2+\tfrac12(a_{d-1}-a_d)^2\Big).
\]
The law of the walk and $F$ are invariant under coordinate permutations, so $(a_c,o_c)_{c\le d}$ is exchangeable. With $\omega:=\E o_c^2$, $\kappa^2:=\frac12\E(a_c-a_{c'})^2$ ($c\ne c'$) and $\E\frac1d\sum_c(a_c-\bar a)^2=\frac{d-1}d\kappa^2$,
\[
\E D_k^2=\omega+\tfrac{d-1}d\kappa^2,\qquad \E A_k^2=\tfrac2d\,\omega+\tfrac1d\,\kappa^2\ \ge\ \tfrac1{d-1}\,\E D_k^2,
\]
as $\frac2d\ge\frac1{d-1}$. Sum over $k$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{ss:proofB}
We use one more ingredient, proved in the Appendix.

\begin{lemma}[lil upper bound for $X+tY$]\label{lem:A}
For every $t\in(0,1]$, almost surely, $\displaystyle\limsup_{n\to\infty}\frac{X_n+tY_n}{\lambda_n}\le\sqrt{1+2t\ov\rho_d+t^2}$.
\end{lemma}

\emph{Step 1: $\ov\rho_d<1$.} Since $Y_n$ is $\cG$-measurable, Theorem~\ref{thm:sym} gives
\[
\rho_n^2\ \le\ \frac{\Var\E[R_n\mid\cG]}{\Var R_n}\ =\ 1-\frac{\E\Var(R_n\mid\cG)}{\Var R_n}\ \le\ \frac{d-2}{d-1}\qquad\text{for every }n.
\]

\emph{Step 2: proof of \eqref{eq:star}.} Let $c>\ov\rho_d$. The event gets smaller as $c$ grows, so we may assume $c\le1$. Put $t:=\min(1,c-\ov\rho_d)$ and $\eps:=t^2/8$; then $tc\ge t\ov\rho_d+t^2$. On the event we have $X_n\ge(1-\eps)\lambda_n$ and $Y_n\ge c\lambda_n$, because $h_d(n)\ge\sigma_d\lambda_n$ and $\psi_{d-2}(n)=\tau_d\lambda_n$. Using $\sqrt{1+u}\le1+u/2$, we get
\[
X_n+tY_n\ \ge\ (1-\eps+tc)\lambda_n\ \ge\ \big(1+t\ov\rho_d+\tfrac58t^2\big)\lambda_n\ \ge\ \Big(\sqrt{1+2t\ov\rho_d+t^2}+\tfrac18t^2\Big)\lambda_n .
\]
By Lemma~\ref{lem:A}, a.s.\ this happens only finitely often.

\emph{Step 3: the conjecture fails.} Suppose the conjecture held for some $d\ge5$. Then for every $\eps>0$ the event in \eqref{eq:star} with $c=1-\eps$ would occur i.o. Now pick $c\in(\ov\rho_d,1)$, let $\eps(c)$ be as in Step 2, and take $\eps\le\min(\eps(c),1-c)$. Since $1-\eps\ge c$, this contradicts Step 2.\qed

\appendix
\section{Proof of Lemma~\ref{lem:A}}\label{app:lil}

We use the block method of \cite[\S5]{DO}, but with a Fuk--Nagaev inequality instead of the Skorokhod embedding. Fix $t\in(0,1]$, put $W_n:=X_n+tY_n$, and
\[
v:=\limsup_{n\to\infty}\frac{\Var W_n}{\varsigma_n^2}=1+2t\ov\rho_d+t^2 ,
\]
using $\Var X_n\sim\Var Y_n\sim\varsigma_n^2$. For $u\ge0$ let $W[u,u+r]:=\ov{R[u,u+r]}/\sigma_d+t\,\ov{V[u,u+r]}/\tau_d$, which has the law of $W_r$. Both coefficients are positive, so \eqref{eq:iter} and $V^Q\ge0$ give, for $u_0\le\dots\le u_q$,
\begin{equation}\label{eq:subW}
W[u_0,u_q]\ \le\ \sum_{l=1}^qW[u_{l-1},u_l]+\Big(\frac 1{\sigma_d}+\frac t{\tau_d}\Big)\sum_{l=2}^q\max_{Q}\E V^Q_{u_0,u_{l-1},u_l}.
\end{equation}
We use the Fuk--Nagaev type inequality of Einmahl and Li \cite[Theorem~4]{EL}: \emph{if $Z_1,\dots,Z_K$ are independent, centered, real, $s>2$, $\eta_0\in(0,1]$ and $\delta>0$, then for all $x>0$}
\begin{equation}\label{eq:FN}
\Prob\Big(\max_{k\le K}\Big|\sum_{i\le k}Z_i\Big|\ge(1+\eta_0)\E\Big|\sum_{i\le K}Z_i\Big|+x\Big)\le\exp\Big(-\frac{x^2}{(2+\delta)\Lambda}\Big)+C\sum_{i\le K}\frac{\E|Z_i|^s}{x^s},
\end{equation}
\emph{with $\Lambda:=\sum_{i\le K}\E Z_i^2$ and $C=C(\eta_0,\delta,s)$.}

\begin{lemma}[tail bound]\label{lem:tail}
Let $\eta\in(0,1]$. There are $C,L_0$ such that for $L\ge L_0$ and $x\ge\varsigma_L(\log_2L)^{1/4}$,
\[
\Prob\Big(\max_{n\le L}W_n\ge(1+\eta)x\Big)\le\exp\Big(-\frac{x^2}{(2+\eta)(v+\eta)\varsigma_L^2}\Big)+C(\log L)^{-2}.
\]
\end{lemma}

\begin{proof}
First, for every $s\ge1$,
\begin{equation}\label{eq:max}
\big\|\max_{r\le m}(W_r)^+\big\|_s\le C_s\varsigma_m,\qquad m\ge1 .
\end{equation}
Indeed $(W_r)^+\le|X_r|+|Y_r|$. For $X$, \cite[(5.7)]{DO} gives $\Prob(\max_{r\le m}|X_r|>\lambda\varsigma_m)\le\bar c_{s'}\lambda^{-s'}$ for all $s'\ge3$, $\lambda>0$; its proof uses only \cite[(5.6)]{DO}, following \cite[(3.39)--(3.40)]{BK}, and with \ref{J1} in place of (5.6) it applies to $Y$. Integrate the tails with $s'>s$.

Let $K:=\lceil(\log L)^{1/4}\rceil$, $m:=\lceil L/K\rceil$, $\sigma_i:=im$ and $w_i:=W[\sigma_{i-1},\sigma_i]$, $1\le i\le K$. These are i.i.d.\ copies of $W_m$. If $n\in(\sigma_{i-1},\sigma_i]$, then \eqref{eq:subW} at the points $0,\sigma_1,\dots,\sigma_{i-1},n$, together with \ref{J2}, gives
\[
W_n\le\sum_{j<i}w_j+M_i+CKf_d(L),\qquad M_i:=\max_{r\le m}\big(W[\sigma_{i-1},\sigma_{i-1}+r]\big)^+ .
\]
Since $Kf_d(L)=o(\varsigma_L)$ and $x\ge\varsigma_L(\log_2L)^{1/4}$, the last term is less than $\eta x/3$ once $L$ is large. So on the event in the lemma, either $\max_{k<K}\sum_{j\le k}w_j\ge x+\eta x/3$ or $\max_iM_i\ge\eta x/3$. We take $s=20$; then $\E|w_i|^s\le C\varsigma_m^s$ by \ref{J1}. For large $m$ we have $\Var W_m\le(v+\eta/2)\varsigma_m^2$, and $K\varsigma_m^2\le(1+o(1))\varsigma_L^2$. It follows that $\Lambda=K\Var W_m\le(v+\eta)\varsigma_L^2$, and that $2\E|\sum_iw_i|\le2\Lambda^{1/2}\le\eta x/3$ for large $L$. Applying \eqref{eq:FN} with $\eta_0=1$ and $\delta=\eta$, the first probability is at most
\[
\exp\Big(-\frac{x^2}{(2+\eta)(v+\eta)\varsigma_L^2}\Big)+CK\frac{\varsigma_m^s}{x^s}.
\]
For the second probability, \eqref{eq:max}, Markov's inequality and a union bound give at most $KC\varsigma_m^s(\eta x/3)^{-s}$. Finally, $\varsigma_m\le2K^{-1/2}\varsigma_L\le2K^{-1/2}x$, and therefore $K\varsigma_m^s/x^s\le CK^{1-s/2}\le C(\log L)^{-9/4}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:A}]
Fix $\eta\in(0,1)$, and let $\theta:=1+\eta/4$ and $n_k:=\lfloor\theta^k\rfloor$. Put $x_k:=(1+\eta)\sqrt{v+\eta}\,\lambda_{n_k}$. Because $\lambda_n$ is increasing, for $n_k<n\le n_{k+1}$ the event $\{W_n\ge(1+\eta)^2\sqrt{v+\eta}\,\lambda_n\}$ is contained in $\{\max_{n'\le n_{k+1}}W_{n'}\ge(1+\eta)x_k\}$. For large $k$ we have $x_k\ge\varsigma_{n_{k+1}}(\log_2n_{k+1})^{1/4}$. We apply Lemma~\ref{lem:tail} with $L=n_{k+1}$ and $x=x_k$, and use $\varsigma^2_{n_{k+1}}/\varsigma^2_{n_k}\to\theta$ and $2(1+\eta)^2>(1+\eta/8)(2+\eta)\theta$. This bounds the probability of the larger event by
\[
\exp\Big(-\frac{2(1+\eta)^2\varsigma_{n_k}^2\log_2n_k}{(2+\eta)\varsigma_{n_{k+1}}^2}\Big)+C(\log n_{k+1})^{-2}\le(\log n_k)^{-1-\eta/8}+C(\log n_{k+1})^{-2}.
\]
This is summable in $k$, since $\log n_k\ge\frac12k\log\theta$. By Borel--Cantelli, a.s.\ $W_n<(1+\eta)^2\sqrt{v+\eta}\,\lambda_n$ for all large $n$. Letting $\eta\downarrow0$ proves the lemma.
\end{proof}

\subsection*{Statement on the use of AI}\small
The proofs in this paper were developed with Claude (Anthropic), a large language model. The text was drafted by the model and then revised by the author.


{\small\begin{thebibliography}{99}
\bibitem{AO3} A.~Adhikari and I.~Okada, Strassen's LIL and a phase transition for the capacity of the random walk under diameter constraints, preprint (2025). arXiv:2503.12728.
\bibitem{ASSd} A.~Asselah, B.~Schapira and P.~Sousi, Capacity of the range of random walk on $\Z^d$, \emph{Trans. Amer. Math. Soc.} 370 (2018), 7627--7645. arXiv:1602.03499 (lemma numbering as in the arXiv version).
\bibitem{ASS4} A.~Asselah, B.~Schapira and P.~Sousi, Capacity of the range of random walk on $\Z^4$, \emph{Ann. Probab.} 47 (2019), 1447--1497.
\bibitem{BCR} R.~F.~Bass, X.~Chen and J.~Rosen, Moderate deviations for the range of planar random walks, \emph{Mem. Amer. Math. Soc.} 198 (2009), no.~929. arXiv:math/0602001 (equation and theorem numbering as in the arXiv version).
\bibitem{BK} R.~F.~Bass and T.~Kumagai, Laws of the iterated logarithm for the range of random walks in two and three dimensions, \emph{Ann. Probab.} 30 (2002), 1369--1396.
\bibitem{DO} A.~Dembo and I.~Okada, Capacity of the range of random walk: the law of the iterated logarithm, \emph{Ann. Probab.} 52 (2024), no.~5, 1954--1991. doi:10.1214/24-AOP1692.
\bibitem{EL} U.~Einmahl and D.~Li, Characterization of LIL behavior in Banach space, \emph{Trans. Amer. Math. Soc.} 360 (2008), 6677--6693. arXiv:math/0608687 (theorem numbering as in the arXiv version).
\bibitem{JP} N.~C.~Jain and W.~E.~Pruitt, The range of transient random walk, \emph{J. Analyse Math.} 24 (1971), 369--393.
\bibitem{JP72} N.~C.~Jain and W.~E.~Pruitt, The law of the iterated logarithm for the range of random walk, \emph{Ann. Math. Statist.} 43 (1972), 1692--1697.
\bibitem{Law} G.~F.~Lawler, \emph{Intersections of Random Walks}, Birkh\"auser, Boston, 1991.
\bibitem{Sch} B.~Schapira, Capacity of the range in dimension 5, \emph{Ann. Probab.} 48 (2020), no.~6, 2988--3040. doi:10.1214/20-AOP1442.
\end{thebibliography}}
\end{document}